\documentclass{amsart}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage{microtype}
\UseMicrotypeSet[expansion]{basictext}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Stable equivalence of homotopy 4-spheres and exotically knotted tori},
 pdfauthor={R. İnanç Baykur}}

\allowdisplaybreaks[4]

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\twprod}{\mathbin{\mathchoice
  {\ooalign{\raise1.15ex\hbox{$\scriptstyle\sim$}\cr\hidewidth$\times$\hidewidth\cr}}
  {\ooalign{\raise1.15ex\hbox{$\scriptstyle\sim$}\cr\hidewidth$\times$\hidewidth\cr}}
  {\ooalign{\raise.85ex\hbox{$\scriptscriptstyle\sim$}\cr\hidewidth$\scriptstyle\times$\hidewidth\cr}}
  {\ooalign{\raise.65ex\hbox{$\scriptscriptstyle\sim$}\cr\hidewidth$\scriptscriptstyle\times$\hidewidth\cr}}}}

\newcommand{\x}{\times}
\newcommand{\eps}{\varepsilon}
\newcommand{\bd}{\partial}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\Sc}{\mathcal S}
\newcommand{\PD}{\operatorname{PD}}
\newcommand{\lk}{\operatorname{lk}}
\newcommand{\sm}{\mathbin{\#}}
\newcommand{\AC}{Alp\"oge--Claude}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}
\theoremstyle{definition}
\newtheorem{remark}[lemma]{Remark}
\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\begin{document}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}

\title[Stable equivalence of homotopy 4--spheres and exotically knotted tori]
{Stable equivalence of homotopy 4--spheres\\
and exotically knotted tori}
\author[R. \.{I}. Baykur]{R. \.{I}nan\c{c} Baykur}
\address{Department of Mathematics and Statistics, University of Massachusetts, Amherst, MA 01003, USA}
\email{inanc.baykur@umass.edu}
\date{}

\begin{abstract}
We explain how the homotopy $4$--spheres of \AC\ and OpenAI arise
by torus surgery and knot surgery on $S^4$, respectively, and show
that one stabilization by either $S^2\x S^2$ or $S^2\twprod S^2$
makes them standard. We also obtain two infinite families of smoothly
knotted, topologically trivial tori in $S^4$, distinguished by the
Seiberg--Witten invariants of their double branched covers.
\end{abstract}
\AddToHookNext{cmd/@settitle/before}{\topskip=14pt\relax}
\maketitle
\vspace{-2\baselineskip}

\section{Introduction}

How does one obtain the new homotopy $4$--spheres from the standard
$S^4$? We will see that the \AC\ sphere~\cite{AC} is obtained by
an integral logarithmic transform along a torus $F$, and each of
the OpenAI spheres $X(K_0,K_1)$~\cite{O,M} by a single
Fintushel--Stern knot surgery~\cite{FS}.

In our work with Sunukjian~\cite{BS} we showed that simply connected
$4$--manifolds related by an integral logarithmic transform become
diffeomorphic after summing with one of the two $S^2$--bundles over
$S^2$, $H=S^2\x S^2$ or $Q=S^2\twprod S^2$. Here \emph{either} will
do. Let $U\subset S^3$ be the unknot.

\begin{mainthm}\label{main}
For each knot $K_1$, $X(U,K_1)\cong S^4$, and varying $K_0$ amounts to
knot surgery along a fixed torus in this $S^4$. For any knots
$K_0,K_1$ and any multiplicity one surgery $X$ on $F$,
\[
 X(K_0,K_1)\sm H\cong X\sm H\cong H,\qquad
 X(K_0,K_1)\sm Q\cong X\sm Q\cong Q .
\]
In particular, one stabilization of either kind suffices for any
finite connected sum of these spheres.
\end{mainthm}

Earlier exotic knottings in $S^4$, due to Finashin--Kreck--Viro~\cite{FKV},
Finashin~\cite{Fi}, Havens~\cite{Ha}, Levine--Lidman--Piccirillo~\cite{LLP},
Mati\'c--\"Ozt\"urk--Reyes--Stipsicz--Urz\'ua~\cite{MORSU} and
Miyazawa~\cite{Mi}, were all nonorientable. Orientable examples in
$D^4$ rel boundary were known~\cite{CPP,GHKP,Hay,JMZ}. To our knowledge
the first closed orientable example in $S^4$ was OpenAI's
$2$--sphere~\cite{S}. Adding a single untwisted tube already unknots
it (Remark~\ref{sphere}), so this gives no higher genus examples.

In proving Theorem~\ref{main} we came across two families of exotically
knotted tori. In a tubular neighborhood
$\nu T_0=S^1_a\x(S^1_b\x D^2)$ of either surgery torus, replace the
core of the solid torus by a knot $c$ to get $S^1_a\x c$. For $T_0=F$
take $a,b$ to be the oval and the fiber of Section~\ref{accon}, with
the zero framing. A $(w,1)$ curve $c$ winding $w$ times longitudinally
gives the \emph{cable} $F^{(w)}$. For the knot surgery torus in
$X(U,K_1)$ the solid torus is the exterior $E(U)$ of $U$, and a
crossing circle $c$ for $U$ gives a \emph{crossing torus}.

For an oriented homotopy $S^2\x S^2$ let $I$ denote the absolute value of the
small chamber Seiberg--Witten invariant for either characteristic
class of square eight~\cite{K}.

\begin{mainthm}\label{knots}
The odd cables $F^{(w)}$, $w>0$, and a sequence of crossing tori as
$K_1$ varies give two infinite families of pairwise inequivalent
exotically knotted tori in the standard $S^4$. All are topologically unknotted
and their double branched covers are homeomorphic to $H$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The covers branched along the cables are exotic, with $I=1$, and become diffeomorphic
after summing with $H$. The cables have pairwise nondiffeomorphic
exteriors and unknot after one twisted tube.
\item The covers branched along the crossing tori have $I=0$ in either orientation.
One untwisted tube unknots each crossing torus, as does one ambient
stabilization by $H$.
\end{enumerate}
No exterior in \textup{(i)} is diffeomorphic to one in \textup{(ii)}.
Precisely the multiplicity one surgeries on these tori give homotopy
$4$--spheres. All of them, including the \AC\ sphere and infinitely
many of OpenAI's examples in Theorem~\ref{main}, become standard
after summing with either $H$ or $Q$.
\end{mainthm}

For Theorem~\ref{main} we need not know whether any of these spheres is exotic.
Both theorems use results beyond the
\href{https://math.mit.edu/~drew/exotic4sphere/}{existence statements verified in Lean},
such as the identification of the \AC\ quotient with $S^4$ in~\cite[Appendix~G]{AC}.
Some of these results still await independent refereeing.

The topological isotopy follows from Conway's theorem~\cite{C}.
How do we tell the tori in each family apart? For the cables we
recover $w$ from the values of $I$ on the covers branched along the
surgery cores, using Kronheimer's calculation~\cite{K}. For the
crossing tori we distinguish the spheres downstairs~\cite{M}.

\begin{remark}
In one respect our tori are rather special. Among connected orientable
surfaces of positive genus in $S^4$, only tori can give an \emph{odd}
ordinary Seiberg--Witten invariant upstairs. More generally let $Z$
be the double cover of an integral homology $4$--sphere branched
along such a surface of genus $g$. If the covering involution $\tau$ is anti-symplectic, the fixed
surface is Lagrangian of square zero, so $g=1$. In fact for $g>1$ all
ordinary Seiberg--Witten invariants of $Z$ are even, ruling out any
symplectic structure~\cite{T}. Kyle Hayden pointed out the connection
with Baraglia's work~\cite{B}. Indeed, $H_1(Z;\Z_2)=0$~\cite{HH}, so
$b_1(Z)=0$ and $H^2(Z;\Z)$ has no $2$--torsion. By transfer $\tau^*=-1$
on this group, so $\tau$ takes each $\mathrm{Spin}^c$ structure to its
conjugate and each admits a Real lift. Since $\tau$ fixes no positive
direction, Baraglia's comparison formula allows an odd invariant only
when $b^+(Z)=1$. But $\chi(Z)=2+2g$ and $\sigma(Z)=0$ give $b^+(Z)=g$.
\end{remark}

We recall the constructions in Section~\ref{twocons} and prove Theorems~\ref{main} and~\ref{knots} in Sections~\ref{stable} and~\ref{cables}, respectively.

\subsection*{Conventions}
Homology is integral unless indicated, with $\Z_0=\Z$. We compare
tori up to diffeomorphisms of pairs. These, like diffeomorphisms
of exteriors, may reverse orientation. In Theorem~\ref{knots}(i) we
orient $S^4$ so the cover along $F$ has Kronheimer's symplectic
orientation~\cite{K}.
For a torus $T$ with closed tubular neighborhood $\nu T$ and exterior $P$,
$P(s)$ denotes the filling with meridian $s\in H_1(\bd P)$, primitive up to sign.
Boundary maps matching these \emph{slopes} extend over the fillings, core to core.
For $H_1(P)=\Z$ the \emph{multiplicity} is $|[s]|$.
In the \emph{zero framing} both longitudes die in $H_1(P)$.

\subsection*{Acknowledgements}
This note grew out of our efforts to understand the examples of
\AC~\cite{AC}, OpenAI~\cite{O,M}, Kronheimer~\cite{K} and Szab\'o~\cite{Sz}.
I thank Zolt\'an Szab\'o and Peter Kronheimer for sharing their preprints,
and Nathan Sunukjian and Kyle Hayden for helpful discussions.
I used OpenAI's ChatGPT to analyze the examples,
develop and write up the proofs, and edit this note.

\section{The two constructions}\label{twocons}
We quickly review the two constructions and explain where the surgery tori
in Theorem~\ref{main} come from. Curiously, a four-holed sphere is featured in both,
as a base in one and a fiber in the other.

\subsection{Torus surgery}\label{accon}
\AC~\cite{AC} delete the four sections $y=\pm1\pm x$ of
$\mathbb C^*\x\mathbb {CP}^1$. Over the annulus we have four-punctured
spheres, except at $x=\pm1$ where two punctures come together.
Hence $\chi=0\cdot(-2)+1+1=2$.

Truncating this surface gives eight faces, each a circle bundle over a pair of pants.
After two pairs are identified, the other four give circle bundles over a
four-holed sphere and a twice punctured torus. \AC\ fold each bundle
over a reflection of its base and cap off with two copies of $T^2\x D^2$.
The first fold is free. The second fixes the fibers over a single oval pointwise,
giving our torus $F$.

So far we have the standard $S^4$, as \AC\ split the quotient $Q_L$
into two balls~\cite[Appendix~G]{AC}. To get their exotic sphere $X_L$
they reglue $\nu F$ with meridian $3z-\delta$. Here $z$ is the old
meridian and $\delta,\mu$ are push-offs of the oval and fiber. By their
calculation~\cite[Section~3]{AC}, the exterior $W$ has $\pi_1W=\Z$ generated by $z$,
with $\delta,\mu$ representing $4z,0$. Thus $v=\delta-4z$ and $\mu$
give the zero framing and $3z-\delta=-(z+v)$. As \AC~\cite{AC} observe,
this is an integral logarithmic transform along a smoothly knotted torus,
since any multiplicity one surgery on the unknotted torus gives back $S^4$~\cite{L}.

\subsection{Knot surgery}\label{ocon}
OpenAI~\cite{O} take a four-holed sphere bundle over a pair of pants,
so $\chi=(-2)(-1)=2$. The monodromies about two cuffs are a positive half
twist on holes $p,q$ and a positive full twist on $q,y$. Filling one corner
leaves eight faces, paired by four \emph{bars}. The four resulting $3$--tori
are capped by $T^2\x D^2$.

Two bars can be knotted. Take two zero-framed parallels of a long knot
$K$ in a ball. Inside its tube their exterior is a pair of pants times an
interval. Outside we have the knot exterior $E(K)$~\cite[(2.6)]{O}.
Cross with a circle to get the bar. So knotting a bar trades
$S^1\x E(U)=T^2\x D^2$ for $S^1\x E(K)$, as in~\cite{FS}.

With knots $K_0,K_1$ in the two bars we get $X(K_0,K_1)$.
OpenAI~\cite{O,M} distinguish infinitely many of these spheres by
Khovanov theory. One might now try to show that $X(U,U)$ is standard
and do two knot surgeries. It turns out that we can leave the second
bar knotted.

\section{One stabilization}\label{stable}

We first revisit our round handle argument with Sunukjian~\cite[Lemma~4]{BS}
to see which stabilization we get. Keeping track of spin structures will
also allow us to compare the surgery cores. In both parts of
Theorem~\ref{main} we readily get $Q$. It is for $H$ that the arguments differ.

\subsection{Round handles and torus surgeries}\label{roundsec}
In the product framing a spin structure on $T^3$ gives a character
$\eps\colon H_1(T^3)\to\Z_2$. It extends over the filling along $s$
exactly when $\eps(s)=1$. Write $\Sc(M,c)$ for spin surgery on a circle
$c$, so the spin extends over the trace. By general position only the
free homotopy class up to inversion matters. For $c$ nullhomotopic we
get $M\sm H$, and $M\sm Q$ with the other framing.

If two slopes $s,s'$ on a boundary $3$--torus of a spin $P$ belong to a
common basis and both have value one, then
\begin{equation}\label{round}
                 \Sc(P(s),s')\cong\Sc(P(s'),s)
\end{equation}
relative to the rest of the boundary. Indeed, we read the middle level of the
round $2$--handle $S^1\x D^2_s\x D^2_{s'}$
from either end~\cite[Lemmas~2 and~4]{BS}, and the spin extends over it.

\begin{lemma}\label{cyclic}
Fix a spin structure on a compact $4$--manifold $P$ with $\bd P=T^3$
and $\pi_1(\bd P)\twoheadrightarrow\pi_1P=\Z$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item All multiplicity one fillings become diffeomorphic as pairs with
their cores after summing with $Q$. For those extending the given
spin structure, $H$ also suffices.
\item For extending slopes $s$, spin surgery on a generator of $\pi_1(P(s))$
is independent of both choices.
\end{enumerate}
\end{lemma}
\begin{proof}
First note that $\eta=\eps|_L\ne0$ for $L=\ker(H_1(\bd P)\to H_1(P))$.
Indeed, a regular fiber of a map $P\to S^1$ inducing an isomorphism on
$H_1$ and linear on the boundary gives a spin filling of the longitude
torus. The zero character would give the Lie spin structure, of Arf
invariant one. So we can choose $m$ over $1$ with $\eps(m)=0$.

(a) Take a basis $u,v$ of $L$ with $\eta(u)=\eta(v)=1$. We need only
extend the shears $m\mapsto m+c$ fixing $L$ over $P\sm Q$ for $c=u,v$
and over $P\sm H$ for $c=u\pm v$, as the latter generate $\ker\eta$.

We realize the shear by a torus surgery in a collar $T^2\x(S^1\x I)$.
Drill out a fiber and change its meridian $\rho$ to $\rho+c$. Translating
the fibers by a map of the punctured annulus to $T^2$ of degrees
$0,-c,c$ at the inner end, hole and outer end gives back the collar
with the desired shear up to sign. In either filling the other slope
is nullhomotopic since $c$ dies in $P$, and has spin value $1+\eta(c)$.
Thus the round handle gives $Q$ for $u,v$ and $H$ for $u\pm v$.
We compose the shears on the same stabilization.

(b) Write $s=pm+du$ with $p\ge0$ and $u\in L$ primitive. As $\eps(s)=1$,
$d$ is odd and $\eta(u)=1$. Complete $u$ to a basis $u,v$ as above.
For $p>1$ represent the given generator of $\pi_1(P(s))=\Z_p$ by $0<r<p$.
Then $s'=rm+v$ has value one and spans a primitive plane with $s$,
as two minors are $\pm p,\pm d$ and $\gcd(p,d)=1$.
Now~\eqref{round} trades $r$ in $\Z_p$ for $p$ in $\Z_r$, again a
generator. The Euclidean algorithm brings us to $p=1$, where (a)
applies. For $p=0$ take $r=1$.
\end{proof}

For the unknotted torus the answer in (b) is always $H$. Indeed,
either spin on its exterior extends over some multiplicity one filling,
and all such fillings give $S^4$ by Montesinos' theorem~\cite{L}.

\subsection{The \AC\ sphere}\label{acsec}

Write $X_{n,e}=W(z+nv+e\mu)$, $n,e\in\Z$, for the multiplicity one
surgeries on $F$. Thus $X_{0,0}=S^4$, $X_{1,0}=X_L$ and
$X_{n,e}\sm Q\cong Q$ by Lemma~\ref{cyclic}(a). For $H$ it suffices to compare two
fillings inducing different spins on $W$. The spin from $S^4$ takes
value one on at least one of $v,v+\mu$, as they generate the longitude
lattice. So at least one of $X_{1,0},X_{1,1}$ induces the other spin.

We will trade the surgery on $F$ for one on an unknotted torus $D$.
In between we surger both $D$ and another torus $A$. To see them,
recall the neck $S^1_t\x V$ of the second fold in Section~\ref{accon}, where
$t=\arg\widehat N$ and $V=(S_1\x[-h_0,h_0])/((u,h)\sim(ru,-h))$.
Here $r$ reflects the twice punctured torus $S_1$, exchanging its cuffs.
So $V$ thickens a punctured M\"obius band, $F$ is $S^1_t$ times the
oval and $\delta$ its parallel on $\Sigma=\bd V$ at constant $t$~\cite{AC}.

The separating disk at the nodes cuts $V$ into solid tori $V_{23},V_{13}$.
Crossing their cores with $S^1_t$ gives $A,D$, respectively. In $V_{23}$
take the radial meridian $a$ and angular longitude $b$ of periods $L,2\pi i$.
The displacement $4\pi i-L$ of the oval gives $l=-a+2b$ on the crosscap
boundary. Cutting off the crosscap leaves a pair of pants lifting to
$\Sigma$. Thus $\delta$ is a band sum of $l$ and the cuff longitude $d$
of $V_{13}$. A meridian disk of $V_{13}$ meets $d,\delta$ once each and misses $l$.

Observe that $D$ is unknotted. As $V_{13}$ is a collar of its free
annulus, we can take $D$ to be the binding, the core of $K_2$.
Joining two solid torus pages across a diameter of the binding disk
exhibits $D$ as a Heegaard torus in $S^3$~\cite[Appendix~G]{AC}. The map
$\psi$ of Proposition~G.5 there has meridional degree one and equals
$2\arg x$ off the node on $23$ and $2\arg k_1$ on the cell. Since $x=w$
on $23$ and $t$ rotates $k_2$, we have
\begin{equation}\label{binding}
 \lk(t,D)=\lk(a,D)=0,\qquad |\lk(b,D)|=|\lk(d,D)|=2 .
\end{equation}

\begin{lemma}\label{group}
Let $P=(S^4\setminus\Int\nu(A\sqcup D))(l,-)$. Then
$\pi_1(\bd P)\twoheadrightarrow\pi_1P=\Z$.
\end{lemma}
\begin{proof}
Let $B$ be the image in $\pi_1P$ of the fundamental group of the truncated
complex surface in Section~\ref{accon}. Besides $B$ we need only the crossings
of the face identifications $\Pi_1,\Pi_2$ and of the free folds $25,35$.
Indeed, the drilled neck adds the separating disk times $S^1$ to a collar of
$S^1\x\Sigma$, and $K_1$ adds only relations.

We claim that all four puncture meridians die in $B$. At $x=i$ join $y=0$ by straight spokes to $13,23,24,14$ at $-1-x,1-x,1+x,x-1$
in cyclic order. Along the quarter circles to $x=\pm1$ the diameters
$\pm(1+x),\pm(1-x)$ stay perpendicular. Thus we get the local
meridians up to simultaneous conjugacy at each node. The separating
disk has degrees $(1,-1)$ at $14|23$ and $(1,1)$ at $24|13$~\cite{AC},
so the meridians read $(g,h,g^{-1},h)$. Their product gives
$ghg^{-1}=h^{-1}$. Together with a loop $\xi$ about $x=0$ at $y=\infty$
they generate $B$, as the loops around the nodal values die in this
section. Pure monodromy acts trivially on the abelianized fiber group,
so $[B,B]=\langle h^2\rangle$, already the commutator subgroup of the fiber image.

Here is where we use the filling. We can take $b$ off the seam, whereas
$a$ crosses $\Pi_2$ once. Thus $a=b^2$ puts the $\Pi_2$ crossing $t_1$
in $B$. The relation $(\mu_{13}\mu_{23})^{-1}=t_1\mu_{24}t_1^{-1}$
in Step~1 of~\cite[Lemma~G.6]{AC} uses only the face map $45\to15$
before capping $23$. Abelianizing in $B$ gives $-[g]-[h]=-[g]$.
Thus $h\in\langle h^2\rangle$ has odd order. So does $g$, since $\Pi_1$
identifies $14$ with $24$. But $g$ inverts $h$, whence $h=g=1$.

We are left with $B=\langle\xi\rangle$. The half turn $f$ on $35$
at $w=1/2$ squares to $\xi^{\pm1}$. The triangle at $K_1$ and the
quadrangle at $J_0$ put the $\Pi_1$ and $25$ crossings in
$\langle f\rangle$~\cite[(H3)--(H5)]{AC}. Thus $\pi_1P$ is cyclic,
necessarily infinite since the filling kills at most one of the two
meridian classes. Both come from the boundary. Indeed, besides the
meridian of $D$ we have $\xi$ up to sign on the $13$ cuff, since $x$
is proportional to $1/w$ there, and $a\in\langle\xi\rangle$.
\end{proof}

We now compare $X_{1,e}$, $e=0,1$, with $S^4$ after summing with $H$.
Since the oval runs once over the second core, we can take a section of
$S^1_t\x V$ constant on $V_{23}$ and of degree $e$ on the oval.
In this section twist $k$ times along the meridian disk of $V_{13}$,
taking $d,\delta$ to $d_k,\delta_k$. Each meets the disk once, so its
framing changes by $k$ up to sign. Choose $k=\pm3$ to get the oval
parallel $\delta-3z+e\mu=z+v+e\mu$.

Take the oval, the crosscap core and a joining arc as a spine of $V$.
The meridian dual to the crosscap core annihilates the oval $(\pm2,1)$,
so it and its twist $\alpha_k$ have coordinates $(1,\pm2)$ up to sign in
the original meridians. We glue a circle times a genus two handlebody
to the same exterior using the following disk systems.
\[
\begin{array}{c|l|l}
 &\text{curves surgered in }V&\text{compressing curves}\\ \hline
 X_{1,e}&\text{oval}&\alpha_k,\ \delta_k\\
 M_*=P(d_k)&\text{both cores}&l,\ d_k\ \text{ or }\ l,\ \delta_k\\
 M_D&\text{second core}&a,\ d_k
\end{array}
\]
In the first row the parallelism annulus caps off to give the disk for
$\delta_k$. The point of introducing $M_*$ is that it shares a disk
with each neighbor. Indeed, $\delta_k$ is a band sum of $l,d_k$, so
the two systems in the middle row differ by a disk slide. Modulo two
$\alpha_k=l=a$ and $\delta_k=l+d_k$. Thus all three meridian spaces in
$H_1(\Sigma;\Z_2)$ agree, and the spin from the first row extends over
all three since its quadratic form vanishes on this space.

For each comparison move a neighborhood of the common disk times $S^1$
to the exterior. The spins still agree since this circle generates $H_1$
of the added piece. On the compressed torus we have to compare $l$ with
$\alpha_k$ or $a$. The two slopes have value one but meet algebraically
twice. Their half sum and half difference meet both once and have opposite
spin values. Insert the slope of value one and apply~\eqref{round} twice.
Both neighbors represent the intermediate core up to sign, so we get
the same manifold by spin surgery on either of the two cores.

In the first row this gives $X_{1,e}\sm H$. In the last, $b$ represents
$\pm2$ in the cyclic group of order $|k\pm2|$ by~\eqref{binding}, hence
generates, and its surgery gives $H$ by Lemma~\ref{cyclic}(b) for $D$.
We have thus obtained $X_{1,e}\sm H$ and $H$ by spin surgeries on two
circles in the \emph{same} $M_*$. Both normally generate $\pi_1M_*$
since the results are simply connected. By Lemma~\ref{group} this group is cyclic,
so Lemma~\ref{cyclic}(b) for $P$ gives $X_{1,e}\sm H\cong H$.

\subsection{The OpenAI spheres}\label{bars}

For $X(U,U)$, OpenAI~\cite[Lemma~6.1]{M} use disks separating the strands
in both bars to get a handle decomposition without $1$--handles.
We will use such a disk only in the first bar. By the time we get
to the second one we can put the strand neighborhoods back in,
however knotted the strands may be.

We use the terminology of~\cite{O}. The eight Seifert fibered pieces
or \emph{seams} in the boundary of the central piece $O$ meet in
eleven tori or \emph{slots}. Write $x_i$ for the regular fiber of seam $i$
and $ij$ for the slot between seams $i,j$. Strips in the bars join the
slots in four circuits or \emph{polygons}. See also \href{https://web.stanford.edu/~qren18/blog/s4pc/2026-12-06-fragments.html}{Qiuyu Ren's account}.

\begin{lemma}\label{unknot}
For every knot $K$, $X(U,K)\cong S^4$.
\end{lemma}
\begin{proof}
Let $O^-$ be the bundle of Section~\ref{ocon} before filling $07$.
Of the cuffs $A,B,C$ only $A,B$ exchange $p,q$. The holes $\{p,q\},y,z$
give seams $0,1,2$. Over $A$ we have seam $3$, over $B$ seams $4,6$ and over $C$ seams $5,7$.

We cut the exterior of $O^-$ into copies $V_i$ of $S^1\x D^3$, one per
seam, meeting along solid tori $D_{ij}$ at the slots. Cut each bar along
a solid torus bounded by a cross section of a strip. Its collar fills the
other strips across the cap $T^2\x D^2$, viewing $D^2$ as a rectangle
with the side opposite the cut subdivided at the slots.

We list the polygons of~\cite[(2.3)]{O} in cut order, with the same
sections $x_8,x_9,x_{10}$. Transport the first meridian of each row by
$(x_i,x_r)\mapsto\pm(x_j,kx_j-x_s)$ across $i:r\sim j:s$ with twist
$k$~\cite[Tables~1--2 and (2.2)]{O}.
\[
\setlength\arraycolsep{6pt}
\begin{array}{c|l|l}
  \text{polygon}&\text{slots}&\text{meridians}\\ \hline
 0&03,\ 06,\ 57,\ 05& x_0,\ x_0,\ x_7-x_5,\ x_5-x_0\\
 2&46,\ 17,\ 14& x_6-2x_4,\ x_7-2x_1,\ x_1+x_4\\
 3&24,\ 25& x_2-x_4,\ x_2+x_5\\
 1&13,\ 23& x_8,\ x_9-x_2\\ \hline
 \text{corner}&07& x_7+2x_0
\end{array}
\]

For polygon $0$ we cut bar $03$ along $S^1$ times the separating disk
of~\cite[Lemma~6.1]{M}. Each half has a longitudinal self annulus, so
adds only a collar to its self filling. The external sections are $x_0,x_5-x_0$.

This fills the cable space in bar $67$ along a section. For polygon $2$
we cut the resulting solid torus times an interval at a middle slice.
At $46$ the meridian is $x_6-2x_4$ since $x_0+x_4+x_{10}=x_6$,
$2x_{10}=x_6$ and $x_0=0$.

For polygons $3,1$ take the product sections $x_r-h_{ir}x_i$ given by
\[
 (h_{41},h_{46},h_{50},h_{57})=(-1,2,1,1),\qquad
 (h_{14},h_{17},h_{24},h_{25})=(-1,2,1,-1).
\]
The punctured torus curves and the strand meridians give homology
bases, so maps to $S^1$ realize both choices. Suppressing the $S^1$
factor, we now get a ball in each case. On $45$ the self fillings
attach $2$--handles to opposite ends of a thickened punctured torus
along curves meeting once in projection. A dual arc times $I$ cancels
one, leaving the other longitudinal. On $12$ we have simply put back
the strand neighborhoods, which works for \emph{any} $K$. Cut each
ball along a disk spanning the external annulus core. The last cut gives
$x_8$ and $x_9-x_2=x_3-x_9$, completing the self filling at $3$.
Split $07$ into collars.

We now put the pieces together. Matching meridians suffices, as the
map extends over the solid faces and then over $V_i$ by~\cite{LP}.
In particular $V_i$ is a collar on any face with solid torus complement in $\bd V_i$.

Cap $C_p,C_q$ on the orbit surface $P$ of seam $0$ to get an annulus $P'$.
Take $V_0=D^2_{x_0}\x P'$. Since the meridians at $A,B$ are $x_0$, realize
the sections at $C$ by balancing degrees at $A,B$. Attaching just $D^2\x P$
caps $p,q$, giving a trivial annulus bundle over the pants since $y,z$ are distinguished.

At $B$ the capped rotating piece is a disk mapping torus, so $D_{46}$
has solid torus complement in $\bd V_6$. Absorb $V_6$ into $V_4$.
Both $V_3$ and the enlarged $V_4$ are solid tori times $I$ relative to
the $T^2\x I$ between solid faces where they meet the annulus bundle. On the $y$ side
$x_8=(x_1+x_3)/2$ and $x_1+x_4$ project once around $A,B$, so the
circle bundle extends over two disks. This gives a solid torus times
$I$. Since the complementary faces in $V_1,V_2$ are $D_{17},D_{25}$,
they add only collars. We thus get $S^1\x D^3$ on this side.

At $C$ the two remaining $2$--handles of $V_0$ cancel the $1$--handles
of $V_5,V_7$. Indeed $D_{05},D_{07}$ have solid torus complements by
the section fillings at $25,57$ on $5$ and base degrees one and two at
$57,17$ on $7$. The balls meet along $D_{57}$, unknotted on both sides
since capping $p$ or $q$ at $C$ leaves an annulus mapping torus ending
at $D_{25}$ or $D_{17}$. Their union is a ball with a $2$--handle on
the unknot, zero framed since the boundary is $S^1\x S^2$.
Gluing $S^2\x D^2$ to $S^1\x D^3$ gives $S^4$~\cite{LP}.
\end{proof}

\subsection{Stabilizing knot surgeries}\label{pattern}
We will also need knot surgery in the double covers, so we work a little
more generally. Let $V$ be a compact oriented $4$--manifold with
$\bd V=T^3$ and fix a basis $a,b,s$ mapping to $0,0,1$ in $\pi_1 V=\Z$.
For a knot $J\subset S^3$ with meridian $\mu_J$ and preferred longitude
$\lambda_J$ put
\[
       M(J)=V\cup (S^1_a\x E(J)),\qquad (\mu_J,\lambda_J)=(b,s).
\]
Thus $M(U)=V(s)$. Gluing in $V$ kills $a,\mu_J$, hence the product group
and $s=\lambda_J$. So $M(J)$ is simply connected and has the form of $M(U)$
by the marked homology equivalence $E(J)\to E(U)$ given by abelianization.

We next do surgery on $T=S^1_a\x c$ for a knot $c\subset E(J)$
unknotted in $S^3$. Write $w=\lk(J,c)$, $p=\mu_c$, $q=\lambda_c$.
In the exterior $B$ of $T$, killing $a,\mu_J$ leaves us with
$\pi_1E(c)=\Z$ generated by $p$. Since $a,q$ die, filling along
$dp+jq+ea$ gives $\pi_1=\Z_{|d|}$.

Let $J_j$ be the image of $J$ after surgery along $p+jq$ on $c$. Then
\begin{equation}\label{patternformula}
 B(p+jq+ea)=M(J_j)\quad\text{with }s\text{ replaced by }s'=s+jw^2b+ew a .
\end{equation}
Indeed, rotating the circle factor by $-e$ times linking with $c$
removes $ea$ and fixes $a,b$. This gives $S^1_a\x E(J_j)$. We only
have to locate the new preferred longitude. In the homology of the
link exterior $q=wb$ and $s=wp$. After filling, $s=w(-jq-ea)$, so
$s'$ generates the kernel on first homology in the original coordinates.

\begin{lemma}\label{knot}
If $M(U)$ is spin, $M(J)\sm P\cong M(U)\sm P$ for $P=H,Q$.
\end{lemma}
\begin{proof}
For $H$ we surger just one circle, the knot meridian. Compare~\cite{Ba}
for simply connected exteriors. The spin from $M(U)$ extends over $M(J)$
since $\eps(s)=1$ and $\lambda_J$ bounds a Seifert surface. By the proof
of Lemma~\ref{cyclic} we can arrange $\eps(b)=1$, replacing $b$ by $b+a$
if necessary. This shear extends by rotating the circle factor according
to linking with $J$. As $\mu_J$ dies in $V$, surgery in the torus framing
gives $M(J)\sm H$, independent of $J$ by~\cite[Lemma~2.4]{S}.

If $w=0$, we can even replace $J$ by a split unknot after summing
with $H$, keeping $T$ fixed as needed in Theorem~\ref{knots}(ii). Indeed, the
shear can be taken constant near $c$. The framed spine isotopy of~\cite{S}
works in $S^1_a\x E(c)$ since $J$ is nullhomotopic there and the zero
framings induce the same spin.

For $Q$ we change crossings. Take $c$ bounding a crossing disk meeting
$J$ twice with opposite signs. Since $w=0$, we have $s'=s$
in~\eqref{patternformula}. A crossing change thus amounts to replacing
the filling $p$ by $p\pm q$. Lemma~\ref{cyclic}(a) applies at each step
of an unknotting sequence, with the same copy of $Q$ throughout.
\end{proof}

\subsection*{Completion of the proof of Theorem~\ref{main}}
Fix $K_1$ and start with $X(U,K_1)\cong S^4$ by Lemma~\ref{unknot}.
Push the knot exterior in~\cite[(2.6)]{O} into bar $03$, keeping the
marking on a collar. Replacing $U$ by $K_0$ is knot surgery with
$a=\pm x_3$, $b=\mu_U$, $s=\lambda_U$. It remains to check the group
of $V=X(U,K_1)\setminus\Int(S^1_a\x E(U))$.

The abelian image argument in~\cite[Lemma~2.1]{O} uses only $O,45,67$.
The initial transports in the proof of Theorem~2.2 there still give
$2x_2=3x_2=0$, killing the image of $\pi_1 O$. The other bar groups
die as before. In $03$ killing the strand meridians kills their product
$\mu_U$, leaving only $\lambda_U$ by~\cite[(2.6)]{O}. The cap circuits
$1,2,3,0$ successively eliminate the graph letters of $12,67,45,03$,
each occurring once in its relation. Thus $\pi_1 V$ is cyclic on
$\lambda_U$, necessarily infinite by Alexander duality.
Lemma~\ref{knot} now gives $X(K_0,K_1)\sm P\cong P$ for $P=H,Q$.
For a connected sum we use the same $P$ on each summand in turn.

\section{Exotically knotted tori}\label{cables}

We now prove Theorem~\ref{knots}. The double cover $Y$ of $S^4$
branched along $F$ is the manifold \AC~\cite{AC} construct before
taking the quotient. By Kronheimer~\cite{K} it is a symplectic exotic
$S^2\x S^2$. How do we tell the odd cables of $F$ apart when their
covers all have $I=1$? We do the surgeries first and then take the covers.

Let $P$ be a torus exterior in $S^4$ with $\pi_1 P=\Z$.
Its multiplicity one fillings are homotopy spheres with topologically
unknotted cores~\cite{C,F}. The double covers branched along these
cores are thus homeomorphic to $H$. Denote the set of their $I$--values
by $\mathcal I(P)$. The oriented exterior determines this set, and so
does any one oriented ramification pair upstairs. Indeed, projection
doubles the meridian $m$ and preserves the longitude lattice $L$.
Thus the fillings upstairs have slopes precisely $m+2L$ up to sign. They agree
modulo two, so even the ramification pairs become diffeomorphic
after summing with $H$ by Lemma~\ref{cyclic}(a).

\subsection{Double branched covers}
We first calculate $\mathcal I(W)$. Let $N_{n,e}$ be the double cover of
$X_{n,e}$ branched along the core. In the connected double cover $C$
of $W$ let $m,u,h$ project to $2z,v,\mu$. As ramification pairs,
\begin{equation}\label{lifts}
 N_{n,e}=C(m+2nu+2eh),\qquad N_{n,e}\sm H\cong N_{0,0}\sm H .
\end{equation}
Here $N_{0,0}=Y$. In the notation of~\cite{AC}, Kronheimer's pencil
coordinates are $(x,(1+x-y)/2)$. Thus $H_0,H_1,H_2,H_3$ correspond to
$14,24,23,13$ and the Lagrangian parallels are $\ell=2m+u$ and $h$.

We treat both parallels at once. As in~\cite[Theorem~11.1]{K}, restrict
a $\mathrm{Spin}^c$ structure on $Y$ with $c_1^2=8$ to $C$. Since the core is nullhomologous,
the restriction is trivial on the boundary and the form on $C$ modulo
its radical is that of $Y$. Thus the small chambers agree. With compatible
homology orientations, Morgan--Mrowka--Szab\'o~\cite[Theorem~1.1 and Remark~1.2]{MMS}
give the signed sum $S$ over extensions as an integral linear function of
the oriented slope. Each slope in~\eqref{lifts} generates $H_1(C)$, so the
extension is unique. On $-Y$ we choose a class of square eight in that
orientation. We will only need linearity there, with possibly different coefficients.

In the symplectic orientation take the canonical structure and let $r=\ell$
or $h$. For $j=0,1,2$ the Luttinger slopes $m+jr$ map to $1+2j$ or $1$
in $H_1(C)$, respectively, so the extensions differ by torsion.
The symplectic forms agree on $C$, so $c_1\cdot[\omega]$ stays negative
and the small chamber is the Taubes chamber. As in~\cite{K}, the canonical
structure contributes a unit and its nontrivial torsion twists contribute zero.
We need not determine the signs. Indeed, $S(m),S(m+r),S(m+2r)$ form
an arithmetic progression in $\{\pm1\}$, hence are all equal. Thus
$S(\ell)=S(h)=0$. Writing the slope in~\eqref{lifts} as
$(1-4n)m+2n\ell+2eh$ gives
\begin{equation}\label{I}
 I(N_{n,e})=|1-4n|\qquad\text{for all }n,e\in\Z .
\end{equation}
We get every positive odd value upstairs, yet at most two pairs downstairs
after summing with $H$.

\begin{remark}
We can also do surgery on $D$ along $(2r+1)m_D-rd$, where $m_D$ is its
meridian and $\lk(d,D)=2$. We get back $S^4$~\cite{L}, but the images
of $F$ for $r>0$ are even topologically distinct. Indeed, in $Y$ the two
lifts of $D$ are homologous via $S^1_t\x S_1$ at height zero extended
into the cells $K_2$ (the reflection reverses the cuffs). Their sum
vanishes by transfer, so both are nullhomologous. Each lifted parallel
misses this bordism and projects with linking number two, hence is the
sum of the two meridians. The resulting covers have $H_1=\Z_{2r+1}$.
\end{remark}

\begin{lemma}\label{invariance}
In the notation of Section~\ref{pattern}, if $M(U)$ is homeomorphic
to $H$, then $I(M(J))=I(M(U))$.
\end{lemma}
\begin{proof}
Compare the fillings $p,p\pm q$ for a crossing change as in Lemma~\ref{knot}.
Again the square eight structures extend uniquely and the small chambers
agree. By~\cite{MMS} it suffices to show the sum over extensions vanishes
for the $q$--filling
$Z=V\cup(S^1_a\x R)$, where $R$ is the exterior of $J$ after zero surgery on $c$.

We have $b_2(Z)=4$ since $\pi_1Z=\Z$ and $\chi(Z)=4$.
Each side of the splitting carries a hyperbolic pair. For $V$ this
follows from the nullhomology of the core in $M(U)$. On the other side
tube the crossing disk along $J$. The resulting punctured torus has
waist parallel to $\mu_J$ and boundary slope $q$. Capping it in $R$
by a disk meeting $p$ once gives a square zero torus in a slice,
dual to $S^1_a\x p$.

Thus both sides have $b^+>0$ and the two pairs span $H_2(Z;\mathbb R)$,
so the Mayer--Vietoris boundary map vanishes. As $T^3$ has zero reduced
monopole Floer homology, the sums over torsion twists
vanish~\cite[Propositions~3.10.1 and~3.11.1(ii)]{KM}. Each sum has only
one term since $H^2(Z;\Z)$ is torsion free.
\end{proof}

\subsection{The odd cables}\label{odd}
For both families set $M(U)=S^4$ and $J=U$ in Section~\ref{pattern}.
Here $\nu T_0=S^1_a\x E(U)$ and $c$ is unknotted in $S^3$.
As $\pi_1B=\Z$, Conway's theorem~\cite{C} gives the topological
unknotting. Precisely the fillings with $|d|=1$ are homotopy spheres.
By~\eqref{patternformula} and Lemma~\ref{knot},
$B(p+jq+ea)\sm P\cong V(s')\sm P$ for $P=H,Q$.

The double cover of $S^3$ branched along the dual unknot $c'$ is $S^3$.
As $\lk(U_j,c')=\pm w$, the covering character kills $a,b$ and sends
$s$ to $w\bmod2$. Thus $U_j$ has one lift for odd $w$ and two for even $w$.

For the cables $(V,a,b,s)=(W,v,\mu,z)$, so $V(s')=X_{ew,jw^2}$
and Section~\ref{acsec} gives both stabilizations. Write $B_w$ for the
exterior of $F^{(w)}$, with $F^{(1)}$ isotopic to $F$.

For odd $w$ lift a Seifert surface of $U_j$ transverse to $c'$. The lifted
knot has meridian projecting to $\mu_U$ and longitude to $2\lambda_{U_j}$.
So we have knot surgery on $N_{ew,jw^2}$ with product circle $u$ and knot
meridian $h$. By~\eqref{lifts}--\eqref{I} and Lemmas~\ref{knot} and~\ref{invariance}
all the covers stabilize to $Y\sm H$ and
\begin{equation}\label{recover}
             \mathcal I(B_w)=\{\,|1-4ew|\mid e\in\Z\,\}.
\end{equation}
For the cables themselves, $j=e=0$, so $I=1$ for every $w$.
Since $I(H)=0$ by positive scalar curvature, all the cables are smoothly
knotted. We do not know how many diffeomorphism types their covers represent.

Can we recover $w$ even if we forget orientations? The exterior or the ramification pair
determines the sets $\mathcal I(\pm B_w)$ up to order. Within each set the squares agree modulo $w$. Indeed, the slopes
$m+2ew u+2jw^2h$ agree modulo $w$ and by Lemma~\ref{invariance} we still have the absolute value of a
linear form in either orientation. But~\eqref{recover} contains
$4w\pm1$, whose squares differ by $16w$. So $w$ is the largest such odd modulus.

\subsection{Crossing tori}\label{crossing}
We adapt a construction of Hoffman and Sunukjian~\cite{HS} of exotically
knotted nullhomologous tori in larger $4$--manifolds such as K3.
See also Torres~\cite{To} and, for rim surgery, Fintushel--Stern~\cite{FSr}.

For a crossing circle $c$ in the knot surgery description of $X(U,K_1)$ we have $w=0$, so
$s'=s$ in~\eqref{patternformula}, giving both stabilizations.
Now $U_j$ has two lifts $L_1,L_2$, so the cover branched along
the core is $S^1_a\x E(L_1\cup L_2)$ capped by two copies of $V$.
Cross a joining arc with $S^1_a$ and cap in the two copies of $V$ to
get a dual to the square zero torus $R=\{*\}\x\bd\nu L_1$.
Thus every class $k$ of square eight pairs nontrivially with $R$.
Orient $R$ so $-k\cdot R>0$. Then $-k$ lies in the cone of $\PD[R]$,
giving the small chamber, where adjunction~\cite{OS} would give
$-k\cdot R\le0$ for a basic class. Hence $\mathcal I(\pm B)=\{0\}$,
distinguishing $B$ from every $B_w$ by~\eqref{recover}.

After summing with $H$ we can replace $U$ by a split unknot keeping
$T$ fixed, by the proof of Lemma~\ref{knot}. Now $c$ bounds a disk
off $U$, so $T$ bounds a solid torus with nullhomotopic core and is
unknotted. Compare~\cite{AKMRS}.

To tell the crossing tori apart we go back downstairs. In~\cite[Figure~4]{O}
encircle the two full twists of $K(p)$ on $23$ above the infection
circle on $12$. The disk misses this circle and meets the knot twice
with opposite signs. Undoing the twists leaves the unlink, as the
infection circle slides off the top $12$ cap. Since infection and
untwisting commute we get $U$ with a dual crossing circle $c$.
For $K_1=K(q)$, restoring the twists gives
\[
 X(K(p),K(q))=B(\mu_c\pm2\lambda_c)\cong B(\mu_c\pm2\lambda_c+a).
\]
Indeed, the shear adding $a$ to $\mu_c$ extends over $B$ since $w=0$.
The last surgery is integral. For the prime pairs in~\cite[Theorem~1.3]{M}
we get pairwise distinct oriented exotic spheres, so the tori are knotted~\cite{L}.

How many of these spheres come from one pair $(S^4,T)$? It determines
$\mu_c$ up to sign. In the longitude lattice $L$ take the subgroup $A$
of $u$ for which the shear $\mu_c\mapsto\mu_c+u$ fixing $L$ extends over $B$.
As $a\in A$, $\lambda_c$ generates $L/A$. Adding $u\in A$ to $\lambda_c$
gives the same filling by the shear along $\pm2u$. As $L/A$ is cyclic it has finitely
many generators. So we get only finitely many spheres per pair and can
pass to a subsequence of inequivalent tori.

\subsection{Internal stabilizations}\label{tubes}
For the cables we use a twisted tube and for the crossing tori an
untwisted one. Both tubes are standard since the meridian generates
the complement group~\cite{BS2}. Crossing a band move with a
circle gives isotopic surfaces after adding a tube across the
band on either side. Just push the tube around the circle. For a move
between knots the tube is twisted, as a coherent band would split the knot.

For $w\ge3$ the $(1,0)$ and $(w-1,1)$ curves on the cabling torus
meet once. The two resolutions give $(w,1)$ and $(w-2,1)$.
Crossing with $S^1_a$, we use the same twisted tube down to
$F^{(1)}$, isotopic to $F$. One last band move suffices. In the folded
neck $\delta,d$ cobound a punctured M\"obius band, an annulus with one
orientation reversing band. Crossing with $S^1_t$ takes $F$ to the
unknotted binding $D$.

A twisted tube adds two standard projective planes of opposite signs,
hence $Q$ upstairs~\cite{JMMZ}. Applying this to $F$ and using
Lemma~\ref{cyclic}(a) in~\eqref{lifts} gives
$N_{n,e}\sm Q\cong Y\sm Q\cong H\sm Q$ for all $n,e$.

For the crossing tori return to the tubed crossing disk $P\subset E(U)$
of Lemma~\ref{invariance}, with $\bd P=c$. Its waist is nonseparating
and parallel to $b=\mu_U$. As $b$ dies in $V$, the parallelism annulus
in a slice caps off in $V$ to an immersed disk with interior disjoint
from $S^1_a\x P$. So one untwisted tube suffices~\cite[Remark~10]{BS2}.

\begin{remark}\label{sphere}
OpenAI's $2$--sphere also unknots after one untwisted tube.
In~\cite[Figures~1 and~2]{S}, take a circle $\gamma$
just below the top of the slab enclosing $p,q$ but not $r$.
After the $w$--filling the other side of $\gamma$ is a disk containing
$r$. Puncture it at $r$, cross with $S^1_s$ and fill along $s-2c$.
This gives a solid torus bounded by $S^1_s\x\gamma$ and pierced once
by $d$. After surgery the punctured solid torus runs from the belt
sphere to $S^1_s\x\gamma$, giving the tube.

After interchanging $w,d$ as in~\cite{S}, we still have
$z=d(z^{-1}xz)d^{-1}$ off the torus by~\cite[(2.3)]{S}, since the upper
path to $r$ misses $\gamma$ and the lower face is untouched. Hence
$d=1$ gives $x=z$ and $w=nx^{-1}n^{-1}xz=nxn^{-1}$ since $x^2=s$.
Thus $w$ is freely homotopic to the meridian $c$ off the torus.
Both framings induce the bounding spin, giving a framed isotopy there.
Interchange $s-2c,c$, keeping the new surgery circle off the upper face.
The $c$--filling restores the strands, so the disk inside $\gamma$ above
the drilling circle, crossed with $S^1_s$, spans our torus.
\end{remark}


\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}

\bibitem{AC} L.~Alp\"oge and Claude, \emph{An exotic $4$--sphere},
write-up accompanying the
\href{https://github.com/manolesc/ExoticFourSphere/blob/main/exotic4sphere.pdf}{ExoticFourSphere} project, 2026.
\bibitem{AKMRS} D.~Auckly, H.~J.~Kim, P.~Melvin, D.~Ruberman and H.~Schwartz,
\href{https://doi.org/10.1016/j.aim.2018.10.040}{\emph{Isotopy of surfaces in $4$--manifolds after a single stabilization}},
Adv. Math. \textbf{341} (2019), 609--615.
\bibitem{B} D.~Baraglia, \href{https://arxiv.org/abs/2504.00281}{\emph{Exotic embedded surfaces and involutions
from Real Seiberg--Witten theory}}, Internat. J. Math. \textbf{37} (2026), no.~4, 2650028.
\bibitem{Ba} R.~\.I.~Baykur, \emph{Dissolving knot surgered $4$--manifolds by classical
cobordism arguments}, J. Knot Theory Ramifications \textbf{27} (2018), 1871001.
\bibitem{BS} R.~\.I.~Baykur and N.~Sunukjian,
\emph{Round handles, logarithmic transforms, and smooth $4$--manifolds},
J. Topol. \textbf{6} (2013), 49--63.
\bibitem{BS2} R.~\.I.~Baykur and N.~Sunukjian, \emph{Knotted surfaces in
$4$--manifolds and stabilizations}, J. Topol. \textbf{9} (2016), 215--231, \arxiv{1504.04086}.
\bibitem{C} A.~Conway, \emph{Unknotting orientable surfaces},
\arxiv{2609.06544}.
\bibitem{CPP} A.~Conway, L.~Piccirillo and M.~Powell,
\href{https://ems.press/journals/cmh/articles/14298511}{\emph{$4$--manifolds with boundary and fundamental group $\Z$}},
Comment. Math. Helv. \textbf{100} (2025), 323--420.
\bibitem{Fi} S.~Finashin, \emph{Exotic embeddings of $\#_6\mathbb{RP}^2$ in the
$4$--sphere}, Proc. G\"okova Geometry-Topology Conf. 2008 (2009), 151--169.
\bibitem{FKV} S.~Finashin, M.~Kreck and O.~Viro, \emph{Non-diffeomorphic but
homeomorphic knottings of surfaces in the $4$--sphere}, Lecture Notes in Math.
\textbf{1346} (1988), 157--198.
\bibitem{FSr} R.~Fintushel and R.~J.~Stern,
\href{https://arxiv.org/abs/dg-ga/9705009}{\emph{Surfaces in $4$--manifolds}},
Math. Res. Lett. \textbf{4} (1997), 907--914.
\href{https://arxiv.org/abs/math/0511707}{Addendum, arXiv:math/0511707}.
\bibitem{FS} R.~Fintushel and R.~J.~Stern, \emph{Knots, links, and
$4$--manifolds}, Invent. Math. \textbf{134} (1998), 363--400.
\bibitem{F} M.~H.~Freedman, \emph{The topology of four-dimensional
manifolds}, J. Differential Geom. \textbf{17} (1982), 357--453.
\bibitem{GHKP} G.~Guth, K.~Hayden, S.~Kang and J.~Park,
\href{https://doi.org/10.2140/gt.2026.30.3293}{\emph{Doubled disks and exotic satellite surfaces}},
Geom. Topol. \textbf{30} (2026), 3293--3332.
\bibitem{HH} I.~Hambleton and J.-C.~Hausmann, \emph{Conjugation spaces
and $4$--manifolds}, Math. Z. \textbf{269} (2011), 521--541.
\bibitem{Ha} A.~Havens, \emph{Equivariant surgeries and irreducible embeddings
of surfaces in dimension four}, Ph.D. thesis, UMass Amherst, 2021.
\bibitem{Hay} K.~Hayden, \emph{Exotically knotted disks and complex curves}, \arxiv{2003.13681}.
\bibitem{HS} N.~R.~Hoffman and N.~S.~Sunukjian,
\emph{Null-homologous exotic surfaces in $4$--manifolds},
Algebr. Geom. Topol. \textbf{20} (2020), 2677--2685.
\bibitem{JMMZ} J.~Joseph, J.~Meier, M.~Miller and A.~Zupan, \emph{Bridge trisections
and classical knotted surface theory}, Pacific J. Math. \textbf{319} (2022), 343--369.
\bibitem{JMZ} A.~Juh\'asz, M.~Miller and I.~Zemke,
\href{https://doi.org/10.2140/gt.2021.25.2963}{\emph{Transverse invariants and exotic surfaces in the $4$--ball}},
Geom. Topol. \textbf{25} (2021), 2963--3012.
\bibitem{K} P.~B.~Kronheimer, \emph{A symplectic homotopy $S^2\x S^2$
and surgeries on its fixed torus},
\href{https://hexagonmath.org/pdf/2612.00992v1}{Hexagon 2612.00992v1}.
\bibitem{KM} P.~Kronheimer and T.~Mrowka, \emph{Monopoles and
three-manifolds}, Cambridge University Press, 2007.
\bibitem{L} K.~Larson, \href{https://arxiv.org/abs/1502.06834}{\emph{Surgery on tori in the $4$--sphere}},
Math. Proc. Cambridge Philos. Soc. \textbf{164} (2018), 109--124.
\bibitem{LP} F.~Laudenbach and V.~Po\'enaru,
\emph{A note on $4$-dimensional handlebodies},
Bull. Soc. Math. France \textbf{100} (1972), 337--344.
\bibitem{LLP} A.~S.~Levine, T.~Lidman and L.~Piccirillo,
\emph{New constructions and invariants of closed exotic $4$--manifolds}, \arxiv{2307.08130}.
\bibitem{MORSU} G.~Mati\'c, F.~\"Ozt\"urk, J.~Reyes, A.~I.~Stipsicz and
G.~Urz\'ua, \emph{An exotic $5\mathbb{RP}^2$ in the $4$--sphere}, \arxiv{2312.03617}.
\bibitem{Mi} J.~Miyazawa, \emph{A gauge theoretic invariant of embedded surfaces
in $4$--manifolds and exotic $P^2$--knots}, \arxiv{2312.02041}.
\bibitem{MMS} J.~W.~Morgan, T.~S.~Mrowka and Z.~Szab\'o,
\emph{Product formulas along $T^3$ for Seiberg--Witten invariants},
Math. Res. Lett. \textbf{4} (1997), 915--929.
\bibitem{S} OpenAI, \href{https://github.com/openai/math/blob/main/preprints/A-smoothly-knotted-two-sphere-with-infinite-cyclic-knot-group-December-4-2026/paper.pdf}{\emph{A smoothly knotted two-sphere with
infinite cyclic knot group}}, preprint, December 2026.
\bibitem{O} OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Exotic-four-spheres-detected-by-Khovanov-homology-December-4-2026/paper.pdf}{\emph{Exotic four-spheres detected by Khovanov homology}},
preprint, December 2026.
\bibitem{M} OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/The-connected-sum-monoid-of-smooth-homotopy-four-spheres-December-4-2026/paper.pdf}{\emph{The connected-sum monoid of smooth homotopy four-spheres}},
preprint, December 2026.
\bibitem{OS} P.~Ozsv\'ath and Z.~Szab\'o,
\href{https://arxiv.org/abs/math/0005268}{\emph{Higher type adjunction inequalities in Seiberg--Witten theory}},
J. Differential Geom. \textbf{55} (2000), 385--440.
\bibitem{Sz} Z.~Szab\'o, \emph{An exotic symplectic
$\mathbb{CP}^2\sm\overline{\mathbb{CP}}{}^2$},
\href{https://hexagonmath.org/pdf/2612.01009v1}{Hexagon 2612.01009v1}.
\bibitem{T} C.~H.~Taubes, \emph{The Seiberg--Witten invariants and
symplectic forms}, Math. Res. Lett. \textbf{1} (1994), 809--822.
\bibitem{To} R.~Torres,
\href{https://doi.org/10.5802/aif.3685}{\emph{Smoothly knotted and topologically unknotted nullhomologous surfaces in $4$--manifolds}},
Ann. Inst. Fourier (Grenoble) \textbf{75} (2025), 2501--2527.
\end{thebibliography}
\end{document}